\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{mathptmx}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage[letterpaper,hmargin=0.98in,vmargin=0.94in]{geometry}
\usepackage{fancyhdr}

\usepackage{microtype}
\usepackage[dvipsnames]{xcolor}
\usepackage[colorlinks=true,linkcolor=blue!50!black,citecolor=blue!50!black,urlcolor=blue!50!black]{hyperref}

\usepackage{orcidlink}
\allowdisplaybreaks[1]
\makeatletter
\renewcommand{\paragraph}{\@startsection{paragraph}{4}{\z@}%
  {1.6ex \@plus .5ex \@minus .2ex}{-1em}{\normalfont\normalsize\bfseries}}
\makeatother
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\one}{\mathbf 1}
\newcommand{\N}{\mathbb N}
\newcommand{\Z}{\mathbb Z}
\newcommand{\PP}{\mathbb P}
\newcommand{\HH}{\mathcal H}
\newcommand{\RR}{\mathcal R}
\newcommand{\MM}{\mathcal M}

\newcommand{\eps}{\varepsilon}
\newcommand{\dd}{\,\mathrm d}
\newcommand{\vp}{\varphi}
\newcommand{\e}{\mathrm e}
\newcommand{\smin}{P^-}
\newcommand{\ssp}{\operatorname{span}}

\newcommand{\arxiv}[1]{\mbox{\href{https://arxiv.org/abs/#1}{arXiv:#1}}}
\newcommand{\hexp}[1]{\href{https://hexagonmath.org/#1}{Hexagon #1}}
\numberwithin{equation}{section}
\title{Multiplicity of Recurring Gaps in Isolated\\Clusters of Consecutive Primes}
\hypersetup{pdftitle={Multiplicity of Recurring Gaps in Isolated Clusters of Consecutive Primes},pdfauthor={Muhamad Wakid},pdfsubject={Analytic number theory},pdfkeywords={Consecutive primes, de Polignac numbers, prime clusters, sieve methods, lower Banach density}}
\author{Muhamad Wakid~\orcidlink{0009-0008-6274-778X}}
\date{January 2027}

\begin{document}
\maketitle
\thispagestyle{fancy}
\begin{abstract}
We count the normalized strings of consecutive primes in which a prescribed gap recurs. Fix a depth $r\ge0$, a positive integer $a$ and $0<\eta<1/3$. For all sufficiently large integers $X$, at least $(1/3-\eta)X$ indices $1\le n\le X$ have the following property. For each such $n$ there are a length $800r+101\le t\le K(r)$ and a position $j$ for which the gap $2an$ occurs at position $j$ in at least $\kappa X^{t-2}$ distinct strings of $t$ primes of span at most $2aX$, where $\kappa=\kappa(r,\eta)>0$. Each string recurs infinitely often with at least $r$ further primes on each side of the gap and with both exterior gaps at least a constant times $\log p\,\log_2p\,\log_4p/\log_3p$, where $p$ starts the string. All positive differences within a string are distinct. Among these strings one can select at least $\kappa X$ such that any two share only the difference $2an$. Both exponents of $X$ are optimal. For fixed multiplicity and unrestricted span, the qualifying indices have lower Banach density at least $1/3$. For sublinear multiplicity with a relaxed span bound, they have lower asymptotic density at least $1/3$. We also prove that $2$ is the sharp coefficient of a square-divisor correction to Merikoski's pointwise inequality at his chosen sieve exponents and verify the sieve bound analytically for fixed shifts.
\end{abstract}
{\small\noindent\textit{MSC2020.} Primary 11N05. Secondary 11N36, 11B05, 05C35.\par
\par}
\setlength{\abovedisplayskip}{7pt plus 2pt minus 2pt}
\setlength{\belowdisplayskip}{7pt plus 2pt minus 2pt}

\section{Introduction}\label{intro}

A positive integer $d$ is a de Polignac number if infinitely many pairs of consecutive primes have difference $d$. Each occurrence gives more information than the value of $d$. It specifies the relative positions of the primes preceding and following the pair. We ask how many of these larger configurations can themselves recur, with the gap at a prescribed depth and the whole configuration separated from the rest of the primes.

For example, the offset lists $(0,2,6)$ and $(0,4,6)$ have the same set of differences but distinct ordered gaps. We distinguish these lists but count all translates of either list only once. We shall also select families in which any two strings share only the distinguished distance, even when distances between nonadjacent primes are included.

\subsection{Patterns and gap indices}
Write $\N=\{1,2,\ldots\}$ and let $\log_j$ denote the $j$-fold iterated natural logarithm. For sufficiently large $x$ put
\begin{equation}\label{scale}
 \RR(x)=\frac{\log x\,\log_2 x\,\log_4 x}{\log_3 x}.
\end{equation}
Fix integers $r\ge0$ and $a\ge1$. The index $n$ represents the gap $d=2an$. For each positive integer $d$ one may specify a set
\begin{equation}\label{forbidden}
 F_d\subseteq\N\setminus\{d\},\qquad F_*=\sup_{d\ge1}|F_d|<\infty .
\end{equation}
The empty sets give the unrestricted case.

Let $U=(0=u_1<u_2<\cdots<u_t)$ be a normalized list of integers. Write
\begin{equation}\label{differences}
 \ssp U=u_t,\qquad \Delta(U)=\{u_v-u_w:1\le w<v\le t\}.
\end{equation}
The list is \emph{isolated and recurrent with constant $c$} if for infinitely many primes $p$ the following conditions hold simultaneously. The numbers $p+u_i$ are consecutive primes in the indicated order, the gap preceding $p$ is at least $c\RR(p)$, and the gap following $p+u_t$ is at least $c\RR(p)$.

In counting lists we require all $u_i$ to be multiples of $2a$. For a distinguished position $1\le j<t$ we also require
\begin{align}
 u_{j+1}-u_j&=d,\qquad j-1\ge r,\qquad t-j-1\ge r,\label{depth}\\
 |\Delta(U)|&=\binom t2,\qquad \Delta(U)\cap F_d=\varnothing .\label{distinct}
\end{align}
The first condition in \eqref{distinct} makes the distinguished pair unique. Two such lists for $d$ are \emph{compatible} if
\begin{equation}\label{compat}
 \Delta(U)\cap\Delta(V)=\{d\}.
\end{equation}
Thus compatibility only compares differences within the two lists. Their prime occurrences need not be simultaneous.

Fix $K$ and $c>0$. A type $(t,j)$ is allowed if $800r+101\le t\le K$ and $j$ satisfies the depth inequalities in \eqref{depth}. For real $X\ge1$ let $\mathcal P_{t,j}(n;X)$ be the set of isolated recurrent lists of this type, with constant $c$, satisfying \eqref{depth}--\eqref{distinct} for $d=2an$ and having span at most $2aX$. Write $P_{t,j}(n;X)$ for its size and $C_{t,j}(n;X)$ for the largest size of a pairwise compatible subfamily. Since $u_t/(2a)$ is an integer, replacing $X$ by $\lfloor X\rfloor$ leaves these counts unchanged. For unbounded span, $C_{t,j}(n;\infty)$ denotes the supremum over finite $X$.

\subsection{Main results}
\begin{theorem}[Quantitative multiplicity]\label{main}
For each $r\ge0$ there are $K=K(r)$ and $c=c(r)>0$ with the following property. For $0<\eta<1/3$ there is a constant $\kappa=\kappa(r,\eta)>0$ such that, for every $a\ge1$ and every family \eqref{forbidden}, at least $(1/3-\eta)X$ integers $1\le n\le X$ admit an allowed type $(t,j)$ for which
\begin{equation}\label{mainineq}
 P_{t,j}(n;X)\ge\kappa X^{t-2},\qquad C_{t,j}(n;X)\ge\kappa X.
\end{equation}
This holds for all integers $X\ge X_0(r,\eta,F_*)$. The same type works in both inequalities and may depend on $n$ and $X$.
\end{theorem}

For fixed $n$ write $b_i=(u_{i+1}-u_i)/(2a)$. The positive integers $b_i$ have sum at most $X$, with $b_j=n$. For integer $X\ge n$, before any further restrictions the other $t-2$ gaps can be chosen in exactly $\binom{X-n}{t-2}$ ways, by taking their successive partial sums in $[1,X-n]$. We read this coefficient as zero when $X-n<t-2$. Each compatible list uses $\binom t2-1$ distinct indices other than $n$, taken without reuse from a common set of $X-1$ indices. Hence
\begin{equation}\label{opt}
 P_{t,j}(n;X)\le \binom{X-n}{t-2},\qquad
 C_{t,j}(n;X)\le\frac{X-1}{\binom t2-1}\qquad (1\le n\le X).
\end{equation}
This proves optimality of the two exponents. The lower cutoff for $t$ is a consequence of the partition used in the proof. We make no assertion about the smallest possible $t$.

For $E\subseteq\N$ write
\begin{equation}\label{densities}
 \underline d(E)=\liminf_{X\to\infty}\frac{|E\cap[1,X]|}{X},\qquad
 d_*(E)=\liminf_{L\to\infty}\ \inf_{u\in\Z_{\ge0}}\frac{|E\cap(u,u+L]|}{L}.
\end{equation}
The second quantity is the lower Banach density. We use the same $K,c$ as in Theorem~\ref{main}.

\begin{corollary}[Growing multiplicity]\label{growing}
Let $f:\N\to\N$ satisfy $f(n)=o(n)$ and let $g:\N\to[1,\infty)$ tend to infinity. Put
\begin{equation}\label{dset}
 D=\{n\ge1:C_{t,j}(n;ng(n))\ge f(n)\ \text{for some allowed }(t,j)\}.
\end{equation}
Then $\underline d(D)\ge1/3$. In particular
\begin{equation}\label{logdensity}
 \liminf_{T\to\infty}\ \inf_{u\ge0}
 \frac1T\sum_{\substack{\exp u<n\le\exp(u+T)\\n\in D}}\frac1n\ge\frac13 .
\end{equation}
\end{corollary}

\begin{theorem}[Fixed multiplicity in intervals]\label{banach}
For every fixed positive integer $m$, the set
\begin{equation}\label{em}
 E_m=\{n\ge1:C_{t,j}(n;\infty)\ge m\ \text{for some allowed }(t,j)\}
\end{equation}
satisfies $d_*(E_m)\ge1/3$. Consequently $d_*(2aE_m)\ge1/(6a)$ among all positive integers.
\end{theorem}

For example, take $a=1$, $r=2$ and $F_d=([1,10^6]\cap\N)\setminus\{d\}$. For any fixed $m$, the gap sizes in $2E_m$ have lower Banach density at least $1/6$. For each such gap separately, the $m$ compatible recurring strings can be chosen with the same size and distinguished position. Every other distance in each string exceeds $10^6$. We have $E_{m+1}\subseteq E_m$. The theorems neither identify a particular de Polignac number nor give infinitely many different lists for one fixed $d$. The variable $X$ bounds the offsets. There is no bound here for the first prime realizing a given list.

\subsection{Earlier results and the method}
Banks, Freiberg and Turnage-Butterbaugh \cite{BFT} obtained strings of consecutive primes from admissible tuples. Granville, Kane, Koukoulopoulos and Lemke Oliver \cite{GKKLO} studied how many Dickson tuples one can deduce from a theorem guaranteeing a prime subtuple. The issue in \eqref{mainineq} is to count the entire strings after fixing one consecutive difference and its position. The number of primes in the string is allowed to vary within a fixed finite range.

Let $\mathcal G$ denote the set of de Polignac numbers. Li and Ma \cite[Theorem 1.3]{LM} proved that $d_*(\mathcal G)\ge1/6$. Osman \cite[Theorem 1, (1.7)]{Osman} proved that for each $0<\eta<1/3$ and every integer $X\ge X_0(\eta)$, at least $(1/3-\eta)X$ integers $1\le n\le X$ satisfy $2an\in\mathcal G$, uniformly in $a\ge1$. Taking $r=0$ and all $F_d$ empty in Theorem~\ref{main} recovers this estimate. With the same choices and $a=m=1$, Theorem~\ref{banach} gives $2E_1\subseteq\mathcal G$ and $d_*(2E_1)\ge1/6$, recovering the bound of Li and Ma.

We use the four intervals, residue choices and independent sampling argument of Li and Ma \cite[Lemma 7.1]{LM}. For the bounded span in \eqref{mainineq} we adapt Osman's graph removal argument \cite[Lemmas 11--13]{Osman}, leaving room for translations inside $[0,X]$. When $3\nmid a$, multiplication by $2a$ permutes the residue classes modulo $3$, so the retained sample points must omit a class for the scaled shifts to be admissible. When $3\mid a$, all the scaled shifts are divisible by $3$. In both cases the span is at most $2aX$.

Pintz \cite[proof of Theorem 2]{Pintz} constructed bounded strings between two large gaps. Sun and Pan \cite[Theorem 1.1]{SP} obtained a bounded run followed by a gap at least a constant times \eqref{scale}. Ahmad \cite[Lemma 6, p.~4]{Ahmad} uses a fixed-progression assertion $L(k)$, applied there with $k=50$, to obtain a recurring subset with arbitrarily large gaps on both sides. For a rate in terms of the starting prime we apply the interval sieve of Ford, Maynard and Tao \cite[Theorem 2]{FMT}. Aquila \cite[Appendix A, paragraph on additional units]{Aquila} explains how to protect any fixed admissible set by translation. We adapt this argument by restoring the cover with primes in $(x,Cx]$, in place of $(x^2,2x^2)$, to keep the full construction inside the prescribed primorial. For another covering result with a protected set including the endpoints, see Tong \cite[Theorem 2]{Tong}. Sections~\ref{sec:cover} and~\ref{sec:four} give full proofs of the lemmas on protecting the tuple, avoiding prescribed differences and selecting the samples.

The new counting step is to exclude every list occurring at an index with too few alternatives. A particular normalized list of length $t$ can be realized in $O(X)$ translations. Summing over the indices that fail the first bound in \eqref{mainineq} still costs only $O(\kappa)$ in probability. Lemma~\ref{transition} then produces an adjacent pair from different parts at the required depth, forcing one of the excluded lists. To get the second bound we exploit the independent equation imposed by each additional shared difference.

Sections~\ref{sec:cover}--\ref{sec:uniform} give the proof from a fixed-shift partition result. Sections~\ref{sec:dist}--\ref{sec:close} prove that result using the sieve of Banks, Freiberg and Maynard \cite{BFM} and Merikoski's refinement \cite{Mer}. All references to \cite{Mer} use arXiv version~3. At $\alpha=1/7$ and $\beta=3/14$ we show that twice the number of primes $p\in(N^\alpha,N^\beta]$ whose squares divide the sifted integer suffices to correct \cite[(3.5)]{Mer}, and that the coefficient $2$ is best possible for this pointwise correction. Remark~\ref{rem:scope} shows why this correction leaves the pair bound unchanged. The issue is separate from the divisor overlaps addressed in Section~6 of \cite{Mer}. Our argument requires only a sequence of scales for fixed shifts.

\section{Isolation and an interior gap}\label{sec:cover}
A finite set $\HH$ of distinct integers is admissible if its image modulo each prime omits at least one class. Let $P(y)=\prod_{p\le y}p$ over primes $p$, and denote the set of primes by $\PP$. We write $P^+(m)$ and $\smin(m)$ for the largest and smallest prime factors of $m>1$, with $P^+(1)=1$ and $\smin(1)=\infty$.

\begin{proposition}[Partition for fixed shifts]\label{partition}
For an integer $A\ge1$ put $M=\lceil 3.99A\rceil+1$. Let $K$ be a sufficiently large multiple of $M$. There exist $\eps>0$ and an unbounded sequence of $N$ such that the following holds for each fixed admissible set $\HH$ of $K$ nonnegative shifts and each partition into $M$ equal parts. For all sufficiently large $N$ on the sequence put
\begin{equation}\label{base}
 w=\eps\log N,\qquad W=P(w).
\end{equation}
For every $b\bmod W$ with $(b+h,W)=1$ for all $h\in\HH$, some integer $N<n\le2N$, $n\equiv b\bmod W$, has a prime $n+h$ in each of at least $A+1$ distinct parts.
\end{proposition}

This is a fixed-tuple variant of \cite[Proposition 19]{Mer}. There the primorial omits a possible exceptional prime, and the conclusion uses $[N,2N]$. We use the full primorial and $(N,2N]$ along a sequence of scales. The threshold for $N$ may depend on $\HH$, while $\eps$ is independent of its diameter. We prove Proposition~\ref{partition} in Section~\ref{sec:close}.

\begin{lemma}[Protection inside a long interval]\label{protect}
Let $\HH\subseteq[0,H]\cap\Z$ be a fixed admissible $K$-set with minimum zero and maximum $H$. For all sufficiently large $w$ there is a class $b\bmod P(w)$ such that
\begin{align}
 (b+h,P(w))&=1 &&(h\in\HH),\label{units}\\
 (b+u,P(w))&>1 &&(u\in[-L,H+L]\cap\Z,\ u\notin\HH),\label{cover}
\end{align}
where for a constant $c_0>0$ independent of $H$ one may take
\begin{equation}\label{length}
 L=\left\lfloor c_0 w\,\frac{\log w\,\log_3w}{\log_2w}\right\rfloor .
\end{equation}
\end{lemma}
\begin{proof}
Take $x=w/C$ for a sufficiently large fixed $C$. By \cite[Theorem 2, (3.1)--(3.2)]{FMT} with $B_0=1$, $A=2$ and the short-interval parameter $1/2$, there are constants $c_1,C_1>0$ and classes $a_p\bmod p$ for $p\le x$ leaving at most $C_1 x/\log x$ uncovered integers in $(x,y]$, where
\begin{equation}\label{fmtlen}
 y=c_1x\,\frac{\log x\,\log_3x}{\log_2x}.
\end{equation}
Here a class covers the integers congruent to $a_p$. We will move $\HH$ into the middle third of the interval and alter only a few classes.

Set $v=(\log x)^{10}$. For $p\le v$ exclude the $\nu_p$ distinct classes $a_p-h$ from the translation $T$, where $\nu_p\le\min(K,p-1)$. The proportion predicted by the product of local densities is
\begin{equation}\label{transprod}
 \prod_{p\le v}(1-\nu_p/p)\gg_K (\log v)^{-K}.
\end{equation}
Indeed the factors for $p\le2K$ are bounded below in terms of $K$, and Mertens' theorem handles the remaining factors. To count $T\in[y/3,2y/3]\cap\Z$, truncate inclusion--exclusion at an odd integer $J\sim(\log_2 x)^2$. The Chinese remainder theorem bounds the total rounding error by $\sum_{j\le J}(Kv)^j=x^{o(1)}$. With $S=\sum_{p\le v}\nu_p/p=O_K(\log_3 x)$, the omitted tail of the density is at most $\sum_{j>J} S^j/j!=o((\log v)^{-K})$. The lower Bonferroni bound therefore leaves $\gg_K y/(\log_2 x)^K$ possible translations.

For $v<p\le x$ at most $K(y/p+1)$ integers in the translation interval put some $T+h$ in the class $a_p$. The sum of these bounds is $O_K(y\log_2 x)$. Hence one retained translation meets only $O_K((\log_2x)^{K+1})$ such classes. Delete them. This uncovers at most
\begin{equation}\label{exposed}
 O_K\big((\log_2x)^{K+1}(y/v+1)\big)=o(x/\log x)
\end{equation}
additional positions. Every member of $T+\HH$ now survives.

For fixed $H$, the interval $[T-y/5,T+H+y/5]$ lies in $(x,y]$ for large $x$. Each other uncovered integer $m$ in it must be covered without hitting the tuple. At most $K$ primes in $(x,Cx]$ divide one of the nonzero differences $m-T-h$, since each has absolute value below $x^2$. Choose $C>C_1+3$. The prime number theorem permits us to assign a distinct available prime to each such $m$ in turn and to take $m$ as its covering class. For any unused prime up to $w$ take a class missing $T+\HH$ by admissibility. Finally impose $b\equiv T-a_p\bmod p$ for all the resulting classes. Then $p\mid b+u$ exactly when $T+u\equiv a_p\bmod p$. Since $y/5$ divided by the expression in \eqref{length} without $c_0$ tends to $c_1/(5C)$, any sufficiently small fixed $c_0$ works.
\end{proof}

\begin{lemma}[Interior transition]\label{transition}
For each $r\ge0$ there are $K=4b_0$ and $c>0$ such that any fixed admissible $K$-set partitioned into four equal parts contains a subset with the following properties. Its normalized list is isolated and recurrent with constant $c$, has size between $800r+101$ and $K$, and has an adjacent pair from different parts with at least $r$ further elements on each side.
\end{lemma}
\begin{proof}
Subtract the least shift. In Proposition~\ref{partition} choose
\begin{equation}\label{parameters}
 A=800r+100,\qquad M=3192r+400,\qquad A+1-2r=M/4+1.
\end{equation}
Here $3.99A$ is an integer. Choose $K$ a sufficiently large multiple of $M$ and split each part into $M/4$ equal subparts. Apply Lemma~\ref{protect} at $w=\eps\log N$ and use its class in Proposition~\ref{partition}. Every integer of $[n-L,n+H+L]$ outside $n+\HH$ is composite, since it exceeds $w$ and has a prime divisor at most $w$. Keep all the primes in this interval. The first and last have exterior gaps at least $L$. Uniformly for $N<p\le2N+H$, $L/\RR(p)\to c_0\eps$, so we may take $c=c_0\eps/2$.

Select one prime in each of $A+1$ occupied subparts and order the representatives. Discard the first and last $r$ representatives for the purpose of locating a pair. By \eqref{parameters} the remaining representatives cannot belong to a single original part. In the full list of primes between the first and last remaining representatives there must therefore be an adjacent change of part. The discarded representatives guarantee the depth on both sides of this pair. The list itself still contains all the primes of the interval.

There are finitely many possible subsets and pair positions. Pass to a subsequence on which both are fixed and subtract the least shift in that subset. The first primes tend to infinity, giving the required recurrence.
\end{proof}

\section{Four points and admissible tuples}\label{sec:four}
We first work in units of $2a$. The finite lemma below is Osman's \cite[Lemma 13]{Osman}. We include its short proof to keep track of the interval endpoints.

\begin{lemma}\label{hit}
Let $s\ge1$ be an integer. Suppose $U\subseteq[1,3s]\cap\Z$ meets the set of positive differences of every four distinct points in $[0,3s]\cap\Z$ that occupy at most two classes modulo $3$. Then $|U|\ge s-1$.
\end{lemma}
\begin{proof}
Let $b$ be the least positive integer outside $U$. If $b\ge s$ the first $s-1$ integers belong to $U$. Otherwise consider
\begin{equation}\label{witness}
 0,\ b,\ t,\ t+b,\qquad b<t\le3s-b,\qquad 3\mid b\ \text{or}\ 3\mid t .
\end{equation}
At least one of $t-b,t,t+b$ belongs to $U$.

If $3\mid b$, use $2b<t\le3s-b$. All witnesses exceed $b$. The $3s-3b$ choices of $t$ require at least $s-b$ witnesses, since one witness serves at most three choices. Together with the initial $b-1$ integers this proves the bound.

If $b=3u+i$, $i\in\{1,2\}$, take all $s-2u-1$ multiples of $3$ in the range in \eqref{witness}. The residues of $t-b,t,t+b$ are distinct, so the residue of a witness determines its role and hence $t$. The $2u$ members of $[1,b-1]$ in classes $0,i\bmod3$ cannot be witnesses, since a witness below $b$ must equal $t-b$. This gives $s-2u-1+2u=s-1$.
\end{proof}

\begin{lemma}[Many quadruples in a prescribed span]\label{many}
Let $0<\eta<1/3$. If $E\subseteq[1,X]\cap\Z$ and $|E|<(1/3-\eta)X$, then, for sufficiently large $X$, there are $\gg_\eta X^4$ increasing quadruples in $[0,X]\cap\Z$ using residues $0,1\bmod 3$ only, with all six positive differences outside $E$.
\end{lemma}
\begin{proof}
Following \cite[Lemmas 11--13]{Osman}, form the graph on the specified integers, joining two distinct vertices when their distance is outside $E$. Suppose along a sequence $X\to\infty$ the graph has $o(X^4)$ copies of $K_4$. Since it has $\asymp X$ vertices, the graph removal lemma \cite[Theorem 1.1]{CF} deletes $o(X^2)$ edges to make it $K_4$-free. Let $B$ consist of lengths for which at least $\eta X/30$ edges were deleted. Then $|B|=o(X)$.

Take $s=\lfloor(1-\eta)X/3\rfloor$. Suppose a quadruple in $[0,3s]$ uses at most two residues modulo $3$ and all its positive differences avoid $E\cup B$. At least one translation residue sends its residues into $\{0,1\}$. Using integers of this residue in $[0,X-3s]$ gives at least $\eta X/3-O(1)$ translates. For each fixed pair distinct translations produce distinct edges, so fewer than $6\eta X/30$ translates lose an edge. A clique survives, a contradiction. Lemma~\ref{hit} applied to $(E\cup B)\cap[1,3s]$ now gives
\begin{equation}\label{deficit}
 (1/3-\eta)X+o(X)\ge s-1=(1/3-\eta/3)X+O(1),
\end{equation}
which is impossible. This contradiction along every such sequence gives the uniform lower bound.
\end{proof}

\subsection{Sampling in four sets}
Fix $K=4b_0$ as in Lemma~\ref{transition}. Put
\begin{equation}\label{samples}
 B_K=\prod_{\substack{5\le p\le K\\p\ \mathrm{prime}}}p,\qquad S=b_0 B_K .
\end{equation}
Let $V_1,\ldots,V_4$ be finite nonempty integer sets, each in one residue class modulo $3$, with at most two classes in total. They may overlap. Let $E\subseteq\N$. A choice of one point from each set is good if all four points are distinct and their pairwise distances avoid $E$.

\begin{lemma}[Selection with exclusions]\label{sampling}
Suppose four independent uniform choices are good with probability at least $\rho>0$. For each $d\ge1$ fix $C_d\subseteq\N\setminus\{d\}$ of size at most $D_0$. Draw $S$ independent uniform samples with replacement from each $V_i$, independently across the sets. Write $V=\min_i |V_i|$. With probability at least
\begin{equation}\label{jensen}
 \rho^{S^4}-O_K\big((1+D_0)/V\big)
\end{equation}
all samples are distinct, all choices across the four groups are good, and for every ordered choice of two distinct unordered pairs $P,Q$ of sample positions we have
\begin{equation}\label{asymmetric}
 d_Q\notin C_{d_P}\cup\{d_P\},\qquad
 d_{\{i,j\}}=2a|x_i-x_j|,
\end{equation}
where $x_i$ denotes the sample at position $i$.
\end{lemma}
\begin{proof}
Start with one sample per group. With all other groups fixed, replacing a single draw in one group by $S$ draws raises the conditional probability that every choice is good to the $S$th power. Taking expectations and applying Jensen's inequality at each of the four replacements gives $\rho^{S^4}$, as in \cite[Lemma 7.1]{LM}. Collisions have total probability $O_K(1/V)$. For \eqref{asymmetric}, fix $P,Q$ and expose all samples except one at a position in $Q\setminus P$. The value $d_P$ is fixed. Ignore $d_P=0$, already charged to collisions. At most $2(D_0+1)$ values of the remaining sample are forbidden. The union bound over the bounded number of ordered choices proves \eqref{jensen}. These losses are taken before conditioning on goodness.
\end{proof}

On the event of Lemma~\ref{sampling}, retain $b_0$ samples in one residue class modulo $B_K$ within each group. The four chosen classes need not agree. Multiply the retained points by $2a$. The resulting $K$-set is admissible. It has one residue at $2$, at most two at $3$, at most four at every prime from $5$ to $K$, and fewer than $p$ at $p>K$. Apply Lemma~\ref{transition} with the four groups as parts. Every pair from different groups can be completed to a choice across all four, so the interior transition has gap $d=2an$ with $n\notin E$. Its list has all positive differences distinct, and every other difference avoids $C_d$. Normalizing by the least offset preserves these statements. When the original samples lie in $[0,X]$ the span is at most $2aX$.

\section{Counting the strings}\label{sec:count}
\begin{proof}[Proof of Theorem~\ref{main}]
Fix $r,\eta$ and use the preceding $K,c,S$. For a parameter $\lambda>0$ define
\begin{equation}\label{goodindices}
 E=\{1\le n\le X:P_{t,j}(n;X)\ge\lambda X^{t-2}
                  \ \text{for some allowed }(t,j)\}.
\end{equation}
Assume $|E|<(1/3-\eta)X$. In Lemma~\ref{many} fix the four residues in increasing order of the points by pigeonholing. For each position let $V_i$ be the full corresponding residue class in $[0,X]\cap\Z$. Each set has at least $X/4$ elements for large $X$, and at least a proportion $\rho=\rho(\eta)>0$ of the independent choices are good. Take $C_d=F_d$ in Lemma~\ref{sampling}.

We exclude a further event. For a fixed allowed $(t,j)$ and an ordered selection of $t$ distinct sample positions, exclude the possibility that the corresponding scaled samples, in this order, are a translate of a member of $\mathcal P_{t,j}(n;X)$ for some $1\le n\le X$ outside $E$. There are at most $X$ possible indices, fewer than $\lambda X^{t-2}$ lists for each, and at most $X+1$ translations of any list in sample units. For every such specification the $t$ independent samples are prescribed. Hence the unconditional probability of this event is at most
\begin{equation}\label{losscount}
 X\lambda X^{t-2}(X+1)(4/X)^t\le 2\cdot 4^t\lambda .
\end{equation}
Summing over types and ordered positions costs at most $C_K\lambda$, since $S$ depends only on $K$. Choose $\lambda$ so that $C_K\lambda<\rho^{S^4}/3$ and then $X$ so large that the error in \eqref{jensen} is below $\rho^{S^4}/3$. The remaining event has positive probability.

The selection after Lemma~\ref{sampling} now gives an isolated recurrent list of some allowed type with $n\notin E$. Ordering the corresponding sample positions by their sampled values gives one of the ordered selections excluded above. It follows that $|E|\ge(1/3-\eta)X$. The samples were taken from finite sets, so the prime recurrence assertion was applied only after all offsets were fixed.

It remains to extract a compatible family for each $n\in E$. Choose a witnessing type and divide the offsets by $2a$. With the first coordinate zero there are $t-1$ variables. In addition to the equation for the distinguished pair, impose one further distance $e\ne 2an$ at a specified pair of positions. If $2a\nmid e$ or the specified pair is the distinguished pair there are no solutions. Otherwise the two equations have independent coefficient vectors. Before deleting the first coordinate these are the oriented incidence vectors of two different edges, and deletion is injective on the subspace of vectors of coordinate sum zero. Fixing all variables except those in a nonsingular two-column minor therefore leaves at most one solution. Thus for each $e\ne 2an$ we have
\begin{equation}\label{oneextra}
 \#\{U\in\mathcal P_{t,j}(n;X):e\in\Delta(U)\}
 \le \binom t2 (X+1)^{t-3}.
\end{equation}

Choose one list and discard it and every list sharing any other difference with it. Each choice removes at most $\binom t2^2(X+1)^{t-3}$ lists, including itself since $t\ge3$. Starting with at least $\lambda X^{t-2}$ lists gives at least $\lambda X/(2^{K}\binom K2^2)$ choices. Taking the smaller common constant proves \eqref{mainineq}. No probability bound used the value of $a$, and $F_*$ affected only the threshold for $X$.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{growing}]
Fix $0<\eta<1/6$. Apply Theorem~\ref{main} and discard indices $n<\eta X$. Uniformly on $\eta X\le n\le X$, for sufficiently large $X$ we have $f(n)\le\kappa n\le\kappa X$ and $g(n)\ge1/\eta$. Thus $2aX\le 2an g(n)$ and
\begin{equation}\label{dgrow}
 |D\cap[1,X]|\ge(1/3-2\eta)X .
\end{equation}
Letting $\eta$ decrease to zero gives the first assertion. For $D(x)=|D\cap[1,x]|$ and $1\le y<z$, partial summation gives
\begin{equation}\label{partialsum}
 \sum_{\substack{y<n\le z\\n\in D}}\frac1n
 =\frac{D(z)}z-\frac{D(y)}y+\int_y^z\frac{D(x)}x\,\frac{\dd x}{x}.
\end{equation}
For each $\xi>0$ the integrand factor $D(x)/x$ is at least $1/3-\xi$ outside a fixed initial interval. With $y=\exp u$ and $z=\exp(u+T)$ this initial interval and the endpoints cost $O_\xi(1)$ uniformly in $u\ge0$. Divide by $T$, take the indicated limits and let $\xi$ decrease to zero.
\end{proof}

\section{Fixed multiplicity in every long interval}\label{sec:uniform}
\begin{proof}[Proof of Theorem~\ref{banach}]
Write $E=E_m$. Suppose that $d_*(E)<1/3$. For some $0<\xi<1$ there are arbitrarily long integer intervals $I=(u,u+L]$ on which $|E\cap I|\le(1-\xi)L/3$. Denote the three residue counts of $E\cap I$ modulo $3$ by $E_i(I)$. Taking the less frequent nonzero residue and then a subsequence gives a fixed $h\in\{1,2\}$ such that
\begin{equation}\label{rare}
 E_0(I)+2E_h(I)\le (1-\xi)L/3
\end{equation}
on arbitrarily long intervals.

As in \cite[Lemma 7.1]{LM}, choose four such intervals successively. Put $M_0=0$, $M_i=u_i+L_i$ and let $V_i$ consist of the integers of $(u_i+M_{i-1},M_i]$ in residues $0,0,h,h$, respectively. Each $L_i$ may be chosen so large compared with $M_{i-1}$ that $|V_i|\ge(1-\xi/2)L_i/3$ and the minimum size is arbitrarily large. Every difference from a later choice to an earlier one belongs to the later interval. For any earlier choices the respective numbers of forbidden choices in the last three sets are at most
\begin{equation}\label{badchoices}
 E_0(I_2),\qquad 2E_h(I_3),\qquad E_0(I_4)+2E_h(I_4).
\end{equation}
Thus \eqref{rare} gives a lower bound $(\xi/2)^3$ for the probability of a good choice.

For $d=2an$ with $n\notin E$ and each allowed type separately, choose a maximal compatible family with no span restriction. Greedy selection terminates after at most $m-1$ lists for each type by the definition of $E$. Adjoin to $F_d$ all differences other than $d$ from all these families to form $C_d$. For the remaining $d$ take $C_d=F_d$. Then
\begin{equation}\label{maxfam}
 \sup_d|C_d|\le F_*+K^2(m-1)\binom K2 .
\end{equation}
Apply Lemma~\ref{sampling} with the minimum size sufficiently large. The interior transition gives $n\notin E$ and a list avoiding all previously selected differences except $d$. It cannot be a previously selected list since $t\ge3$. It enlarges the family of its own type, contradicting maximality. This proves $d_*(E)\ge1/3$. Scaling by $2a$ divides the density by $2a$, since the corresponding interval of indices has length $L/(2a)+O(1)$ uniformly in its starting point.
\end{proof}

\begin{remark}
The density constants reflect limits of the difference arguments. Four points in $[0,X]$ always have a distance at most $X/3$. Also, any admissible set occupies at most two classes modulo $6$. Selecting one point from each of four parts therefore forces a cross-part difference in $6\N$, as observed in \cite{LM}. This second observation is in gap units. If $3\mid a$, every $2an$ already belongs to $6\N$. Neither example gives an upper density bound for the actual recurring gaps.
\end{remark}

\section{Distribution on a sequence of scales}\label{sec:dist}
We now prove Proposition~\ref{partition}. The shift set is fixed for the rest of the proof. The two distribution estimates below will be applied to prime indicators and to a product with a separated prime factor. We derive the latter estimate for squarefree moduli directly, keeping the coprimality condition of the principal character.

\subsection{A full primorial}
For a finitely supported sequence $h$ put
\begin{equation}\label{discrepancy}
 \mathcal D(h;q)=\max_{(l,q)=1}\left|
 \sum_{m\equiv l\bmod q} h(m)-\frac{1}{\vp(q)}\sum_m h(m)\right| .
\end{equation}
The second sum includes all $m$. In sums over moduli, a superscript $\flat$ restricts to squarefree moduli. Let $0<\delta<1/100$ and write $D'=N^{1/2-\delta}$. Each required logarithmic saving is fixed before choosing the exponent of the primorial.

\begin{lemma}\label{primeBV}
Given $\delta$ and $H_0>0$, choose $0<\gamma<\min(\delta,1/100)$ sufficiently small and set $\eps=\gamma/100$. Along an unbounded sequence of $N$ with $w,W$ as in \eqref{base}, for any interval $I\subseteq[P,2P]$ let $f_I(m)=\one_{\PP}(m)\one_I(m)$. Then
\begin{equation}\label{bv}
 \sum_{\substack{q\le R\\ W\mid q}}^{\flat}
  \mathcal D(f_I;q)\ll_{\delta,H_0}\frac{P}{\vp(W)(\log N)^{H_0}}
\end{equation}
holds for $P\asymp N$, $R=D'$, and also for $N^{1/7}/2\le P\le 2N^{3/14}$, $R=WN^\gamma$. The bounds are uniform in the endpoints. In the first range the fixed comparability constants may enter the bound.
\end{lemma}
\begin{proof}
We use \cite[Lemma 4.1 and Theorem 4.2]{BFM}, with numbering from arXiv version 2. Write $P_*(T)=T^{1/\log_2T}$. The zero-free region of that lemma, with smoothness bound $P_*(T)$, allows at most one exceptional primitive character of conductor $q\le T$, $P^+(q)\le P_*(T)$, having a zero in
\begin{equation}\label{zero}
 \Re s>1-\frac{c_*}{\log P_*(T)},\qquad
 |\Im s|\le\exp\left(\frac{\log P_*(T)}{\sqrt{\log T}}\right).
\end{equation}
Here $c_*>0$ is an admissible absolute constant. Such a zero is real, and $P^+(q)\gg\log_2 T$.

Put $u=\gamma/50$, $v=3\gamma$. Choose $0<c'<c_*u/(3v)$, independently of $\gamma$. We claim that for infinitely many $N=3^\ell$ there is no exception for any $N^u\le T\le N^v$ when $c_*$ in \eqref{zero} is replaced by $c'$. Otherwise choose an exception in each sufficiently late window. Those chosen for $N$ and $3N$ are both eligible at $T_*=(3N)^v$ with the original constant $c_*$. Indeed their zeros are real, both cutoffs increase, and
\begin{equation}\label{ratio}
 \frac{\log P_*(T_*)}{\log P_*(N^u)}\longrightarrow \frac vu .
\end{equation}
Uniqueness forces a common conductor throughout the tail, contradicting $P^+(q)\gg\log_2 T$. This proves the claim.

In Theorem 4.2 of \cite{BFM} use the constant $c'$ and parameter $\gamma$, taking $\gamma$ sufficiently small for the desired savings. For $N^{1/8}\le x\le 4N$ we have $N^u\le x^{2\gamma}\le N^v$, so the exceptional factor is $1$ on our sequence. The same holds up to any fixed multiple of $N$ for sufficiently large $N$. The prime number theorem gives
\begin{equation}\label{Wsize}
 W=N^{\eps+o(1)}<x^\gamma,\qquad P^+(W)\le w<x^{\gamma/\log_2x}.
\end{equation}
Use $q_0=W$ in that theorem, with exponent $1/2-\delta/2$ for $x\asymp N$ and $1/3$ at the smaller scale. These levels exceed the respective $R$ for all $x\in[P,2P]$ since $\gamma$ is sufficiently small. The result bounds the sum of \eqref{discrepancy} for $\Lambda(m)\one_{m\le x}$, where $\Lambda$ is the von Mangoldt function. Prime powers of exponent at least two cost $O(\sqrt P\,\log^2 P)$ per modulus. Summing over at most $R/W$ moduli gives a power saving relative to $P/W$ in both ranges. Subtraction at the endpoints and partial summation, summing the integrated absolute errors over $q$, give \eqref{bv}. A fixed translate of $(N,2N]$ may be split at $2N$ if necessary, using at most two such intervals at scales comparable to $N$.
\end{proof}

\subsection{A separated prime factor}
\begin{lemma}\label{conv}
Suppose $N^{1/7}/2\le P\le 2N^{3/14}$, $Q=N/P$, and $I\subseteq[P,2P]$. Let $g$ be bounded by a fixed constant, supported on $s\asymp Q$ with $\smin(s)>N^{1/8}$. For any fixed $H_0>0$, taking $\gamma$ sufficiently small in Lemma~\ref{primeBV} gives
\begin{equation}\label{convbv}
 \sum_{\substack{q\le D'\\W\mid q}}^{\flat}\mathcal D(f_I*g;q)
 \ll_{\delta,H_0}\frac{N}{\vp(W)(\log N)^{H_0}},
 \qquad (f_I*g)(m)=\sum_{ps=m}f_I(p)g(s).
\end{equation}
The implicit constant may also depend on the support and size bounds for $g$.
\end{lemma}
\begin{proof}
We separate conductors in the spirit of \cite[Proposition 11]{Mer}. Write $q=Wd$ with $(W,d)=1$. The principal character gives the total over $(ps,q)=1$ divided by $\vp(q)$. All prime factors on the support of the convolution exceed $N^{1/8}$ for large $N$. There are at most a bounded number of such prime divisors of $q$, and the number of possible prime factors $p$ of any one product is bounded. The cost of replacing this restricted total by the one in \eqref{discrepancy} is therefore $O(N^{7/8}/\vp(q))$. This is negligible after summing since
\begin{equation}\label{phisum}
 \sum_{\substack{q\le D'\\W\mid q}}^\flat\frac1{\vp(q)}
 \ll\frac{\log N}{\vp(W)}.
\end{equation}
Here and below $\sum_{j\le x}1/\vp(j)\ll\log(2x)$ follows by expanding $j/\vp(j)=\sum_{e\mid j}\mu^2(e)/\vp(e)$.

Each character modulo $q$ has conductor $ab$, $a\mid W$, $b\mid d$. Put $T=N^\gamma$. We bound the nonprincipal terms with $b\le T$ before taking absolute values over the characters on $W$. For $s$ coprime to $q$ and a reduced residue $l\bmod q$ write $A_s=l\bar s\bmod q$ and put
\begin{equation}\label{center}
 E_q(A_s;We)=
 \sum_{\substack{p\equiv A_s\bmod We\\(p,q)=1}}f_I(p)
 -\frac1{\vp(We)}\sum_{(p,q)=1}f_I(p).
\end{equation}
For this $s$, the coefficient of $g(s)$ in the contribution from nonprincipal characters with outside conductor $b\le T$ is
\begin{equation}\label{proj}
 \sum_{\substack{b\mid d\\ b\le T}}\ \sum_{e\mid b}
 \mu(b/e)\frac{\vp(We)}{\vp(q)} E_q(A_s;We).
\end{equation}
Indeed, orthogonality for all characters on $W$ and the characters on $d$ induced from $e$ gives the uncentered congruence sum. M\"obius inversion over $e\mid b$ restricts the $d$-component to conductor exactly $b$. The subtracted terms sum to precisely the principal contribution since $\sum_{e\mid b}\mu(b/e)=\one_{b=1}$.

Removing the conditions $(p,q)=1$ in \eqref{center} costs $O(\log N)$, since the removed primes divide $q$. Write $b=ek$, $d=ekc$. The absolute coefficient is $1/(\vp(k)\vp(c))$ for squarefree $q$. Using $\sum_s|g(s)|\ll Q$ and summing over $k,c$ bounds the sum of the maxima from \eqref{proj} by
\begin{equation}\label{smallcond}
 \ll Q(\log N)^2\sum_{\substack{e\le T\\(e,W)=1}}^\flat
 \big(\mathcal D(f_I;We)+\log N\big).
\end{equation}
The smaller-scale case of Lemma~\ref{primeBV} with saving $H_0+4$ suffices, as $WT\ll N^{2\eps+\gamma}$ and $P\ge N^{1/7}/2$.

For $b>T$ put $d=bc$ and split $b$ into dyadic ranges $B_1<b\le2B_1$ starting at $T$. A character is induced by a primitive $\chi\bmod ab$. The factors on the support are coprime to $W$, so the only extra restriction required for the induced character is $(ps,c)=1$. For fixed $c$ put
\begin{equation}\label{masks}
 F_c(\chi)=\sum_{(p,c)=1} f_I(p)\chi(p),\qquad
 G_c(\chi)=\sum_{(s,c)=1}g(s)\chi(s).
\end{equation}
After extracting $1/(\vp(W)\vp(c))$, we must bound
\begin{equation}\label{largesum}
 \sum_{a\mid W}\ \sum_{\substack{B_1<b\le2B_1\\(b,W)=1}}
 \frac1{\vp(b)}\sum_{\chi\bmod ab}^{*}|F_c(\chi)G_c(\chi)| ,
\end{equation}
where the star denotes primitive characters and extra restrictions were dropped. The conductor determines $a,b$ uniquely. In a nonempty original range $R=2WB_1\le2D'$. By Cauchy--Schwarz and the multiplicative large sieve \cite[Theorem 9.10]{FI}, also stated in \cite[Lemma 10]{Mer}, \eqref{largesum} is
\begin{align}
 &\ll \frac{\log N}{B_1}\sqrt{PQ(P+R^2)(Q+R^2)}\notag\\
 &\ll N\log N\left(B_1^{-1}+WN^{-1/16}+WN^{-\delta}\right).\label{largecond}
\end{align}
Here we used $1/\vp(b)\ll(\log N)/B_1$, $P,Q\gg N^{1/8}$ and $WB_1\le D'$. The bracket saves a fixed power of $N$ when $\gamma$ is small. Summing over $c$ and all ranges costs at most $O((\log N)^2)$ in addition to $1/\vp(W)$. This proves \eqref{convbv}.
\end{proof}

For completeness, the large sieve bound used in \eqref{largecond} has a short proof. Let $a_n$ be supported on an interval of $H$ consecutive integers and put $S(x)=\sum_n a_n\e^{2\pi\mathrm i nx}$. For primitive $\chi\bmod q$, write $\tau(\chi)=\sum_{b\bmod q}\chi(b)\e^{2\pi\mathrm i b/q}$. The Gauss sum identity gives
\begin{equation}\label{gaussian}
 \tau(\bar\chi)\sum_n a_n\chi(n)
 =\sum_{b\bmod q}^{*}\bar\chi(b)S(b/q),
 \qquad |\tau(\bar\chi)|^2=q ,
\end{equation}
where the star on $b$ denotes reduced residues. We square the absolute values, sum over primitive characters and extend the sum of squares on the right to all characters. Orthogonality gives
\begin{equation}\label{addreduce}
 \frac q{\vp(q)}\sum_{\chi\bmod q}^{*}\left|\sum_n a_n\chi(n)\right|^2
 \le\sum_{b\bmod q}^{*}|S(b/q)|^2 .
\end{equation}
For $q\le R$ these fractions have circular spacing at least $R^{-2}$. On each centered arc of length $R^{-2}$, the value of $|S|^2$ at the center is bounded by its average on the arc plus the integral of its absolute derivative there. Shift the frequencies to $[0,H)$, writing $\widetilde S$ for the resulting polynomial, so that $|\widetilde S|=|S|$. Summing over the disjoint arc interiors, applying Cauchy--Schwarz and then Parseval gives
\begin{equation}\label{lsexplicit}
 \sum_{q\le R}\sum_{b\bmod q}^{*}|S(b/q)|^2
 \le R^2\|\widetilde S\|_2^2+2\|\widetilde S\|_2\|\widetilde S'\|_2
 \le (R^2+4\pi H)\sum_n |a_n|^2.
\end{equation}
Together with \eqref{addreduce} this gives the required estimate, with $H\ll P$ and $H\ll Q$ respectively for the two coefficient sequences in \eqref{masks}.

\begin{remark}\label{weightsError}
We use either distribution estimate with multiplicities bounded by a fixed divisor function $\tau_k(q/W)$, where $\tau_k$ counts ordered factorizations into $k$ factors. For the sequences on the scale $N$ the discrepancy is trivially $O(N/\vp(q))$, since the convolution has bounded multiplicity. Writing $q=Wv$, Cauchy--Schwarz bounds the weighted sum by
\begin{equation}\label{weighted}
 \left(\sum_q\mathcal D(h;q)\right)^{1/2}
 \left(\frac{O(N)}{\vp(W)}
 \sum_{v\le D'}\frac{\tau_k(v)^2}{\vp(v)}\right)^{1/2}.
\end{equation}
The last sum is $\ll_k(\log N)^{O_k(1)}$ by an Euler product with local factors $1+k^2/p+O_k(p^{-2})$. Thus any prescribed fixed saving relative to $N/W$ follows by choosing a sufficiently large initial saving. The same argument works with a sum over a fixed power of $\log N$ separated intervals. All required savings are chosen before $\gamma$.
\end{remark}

\section{Weights for a fixed tuple}\label{sec:weights}
Let $\HH=\{h_1,\ldots,h_K\}$ and choose $b$ as in Proposition~\ref{partition}. Write $\sum_n'$ for summation over $N<n\le2N$, $n\equiv b\bmod W$. All nonzero differences of shifts have absolute value below $w$ for large $N$. Hence if a prime outside $W$ divides some $n+h_i$ it divides no other $n+h_j$. We use
\begin{equation}\label{massnotation}
 B=\frac{\vp(W)}W\log N,\qquad \MM=\frac{N}{W}B^{-K}.
\end{equation}

\subsection{A divisor sum}
For a real smooth compactly supported function $U$ on $[0,\infty)$ define
\begin{equation}\label{div}
 \lambda_U(m)=\sum_{d\mid m}\mu(d)\,U(\log d/\log N).
\end{equation}
Functions on the half-line are understood to be smooth up to zero. We give a form of the divisor-sum calculation of \cite[Lemma 4.1]{Polymath} and \cite[Lemma 4.4]{BFM} that also allows the small-prime adjustment below.

\begin{lemma}\label{divlemma}
Let $k$ be fixed and let $U_i,V_i$ be fixed functions as above. Set $l_i=[d_i,e_i]$. The double prime restricts all $d_i,e_i$ to squarefree positive integers and requires $l_1,\ldots,l_k,W$ to be pairwise coprime. For squarefree $l$ coprime to $W$ let $\sigma(l)=\prod_{p\mid l}\sigma(p)$, with $\sigma(1)=1$, where $\sigma(p)=1/p+O(1/p^2)$ uniformly, with possible dependence on $N$. Then
\begin{align}
 &\sum_{\mathbf d,\mathbf e}^{\prime\prime}
  \prod_{i=1}^k\mu(d_i)\mu(e_i)\sigma(l_i)
  U_i\left(\frac{\log d_i}{\log N}\right)
  V_i\left(\frac{\log e_i}{\log N}\right)\notag\\
 &\hspace{30mm}=B^{-k}\left(\prod_{i=1}^k\int_0^\infty U_i'(t)V_i'(t)\dd t+o(1)\right).
 \label{divasym}
\end{align}
\end{lemma}
\begin{proof}
Extend $\e^t U_i(t)$ smoothly with compact support to the real line and use Fourier inversion with normalization
\begin{equation}\label{fourier}
 U_i(t)=\int_{\mathbb R}\widehat U_i(\xi)\e^{-(1+\mathrm i\xi)t}\dd\xi\qquad(t\ge0),
\end{equation}
and similarly for $V_i$. The transforms decrease faster than every power. Put $z_i=(1+\mathrm i\xi_i)/\log N$ and $z_i'=(1+\mathrm i\xi_i')/\log N$, with $\mathrm i=\sqrt{-1}$ in these exponents. At a prime $p>w$ the factor of the resulting Euler product is
\begin{equation}\label{local}
 1+\sigma(p)\sum_{i=1}^k
 (p^{-z_i-z_i'}-p^{-z_i}-p^{-z_i'}).
\end{equation}
Only one $l_i$ may contain $p$. Absolute convergence for fixed $N$ justifies the interchange, and taking absolute values before cancellation costs at most $\zeta(1+1/\log N)^{O_k(1)}$ times a bounded factor. Frequencies with any absolute value above $\sqrt{\log N}$ therefore contribute $o(B^{-k})$.

Uniformly in the remaining range, \eqref{local} differs by a relative $1+O_k(p^{-2})$ from the product over $i$ of
\begin{equation}\label{euler}
 \frac{(1-p^{-1-z_i})(1-p^{-1-z_i'})}{1-p^{-1-z_i-z_i'}}.
\end{equation}
The product of the relative factors is $1+o(1)$. Extending \eqref{euler} to all primes gives $\zeta(1+z_i+z_i')/(\zeta(1+z_i)\zeta(1+z_i'))$ for each $i$. The factors through $w$ have product $(1+o(1))\vp(W)/W$ for each $i$, since $\sum_{p\le w}(\log p)/p\ll\log w$ and $|z_i|+|z_i'|\ll(\log N)^{-1/2}$. The Laurent expansion at one therefore gives, after omitting those factors,
\begin{equation}\label{kernel}
 (1+o(1))B^{-1}
 \frac{(1+\mathrm i\xi_i)(1+\mathrm i\xi_i')}{2+\mathrm i\xi_i+\mathrm i\xi_i'} .
\end{equation}
The rational factor has polynomial growth. Integrate against the rapidly decreasing transforms and represent the reciprocal denominator by the integral of $\exp(-(2+\mathrm i\xi_i+\mathrm i\xi_i')t)$ over $t\ge0$. Differentiation in \eqref{fourier} identifies the resulting integral as $\int U_i'V_i'$. This proves \eqref{divasym}.
\end{proof}

\subsection{Profiles with prescribed ratios}
Let $F$ be a symmetric nonnegative function of $K$ variables on the positive orthant, a finite sum
\begin{equation}\label{profile}
 F(\mathbf t)=\sum_{\rho}c_\rho\prod_{i=1}^K U_{\rho i}'(t_i),
 \qquad \sum_{i=1}^K\sup\operatorname{supp} U_{\rho i}\le\delta
 \quad\text{for each }\rho .
\end{equation}
All coefficients are real. Denote by $I,J,L$ the squared $L^2$ norms of $F$, of its integral in one variable, and of its integral in two distinct variables, respectively. All integrations are over $[0,\infty)$ in each coordinate. Symmetry makes the choice of coordinates immaterial.

\begin{lemma}\label{profilelemma}
For any fixed $\delta>0$, $\lambda>0$ and sufficiently large $K$, there is a profile \eqref{profile} with $I,J,L>0$ such that
\begin{equation}\label{ratios}
 \frac JI=(1+o_K(1))\frac{\lambda}{K},\qquad
 \frac LI=(1+o_K(1))\frac{\lambda^2}{K^2}.
\end{equation}
\end{lemma}
\begin{proof}
We give the fixed-$\lambda$ construction, following the product profile in \cite[Lemma 4.6]{BFM}. Choose a nonzero smooth nonnegative function $g$ of compact support on $[0,\infty)$ with
\begin{equation}\label{productmom}
 \frac{(\int g)^2}{\int g^2}=\lambda,\qquad
 \frac{\int t g(t)^2\dd t}{\int g^2}<\delta/4.
\end{equation}
Indeed $h(t)=(1+t)^{-1}\one_{[0,T]}(t)$ satisfies $\int h=\log(1+T)$ and $\int th^2=\log(1+T)-T/(1+T)$. Thus $\lambda\int th^2/(\int h)^2$ tends to zero. Fix $T$ large and smooth the cutoff, keeping this ratio below $\delta/4$. For the smoothed $h$, take $g(t)=h(t/s)$ with $s=\lambda\int h^2/(\int h)^2$. This gives \eqref{productmom}.

Decompose $g$ by a finite nonnegative smooth partition of unity on its support into pieces $g_l$ of support diameter less than $\delta/4$. Expand $\prod_i g(Kt_i)$ and retain exactly the terms for which the sum of the upper support endpoints in the $t_i$ variables is at most $\delta$. The resulting $F$ is symmetric, is bounded above by the full product, and agrees with it on $\sum t_i\le\delta/2$. Indeed each scaled support has diameter less than $\delta/(4K)$, so the sum of the upper endpoints for any term nonzero there is at most $3\delta/4$. Each factor is the derivative of $-\int_t^\infty g_l(Ku)\dd u$, so \eqref{profile} holds.

Write $H=\int g^2$, $G=\int g$. For the full product the three integrals are
\begin{equation}\label{fullmom}
 (H/K)^K,\qquad (G/K)^2(H/K)^{K-1},\qquad
 (G/K)^4(H/K)^{K-2}.
\end{equation}
For $I$ the discarded relative mass is bounded by the probability that the sum of $K$ independent variables with density $g^2/H$ exceeds $K\delta/2$. This is $o(1)$ by \eqref{productmom} and Chebyshev's inequality. For $J$ and $L$, expand the square of the inner integral. The common coordinates now have $K-1$ or $K-2$ such variables and the two copies of the integrated coordinates have density $g/G$ after scaling. These extra variables are bounded independently of $K$. The same estimate applied to both copies gives relative loss $o(1)$. Dividing the quantities in \eqref{fullmom} proves \eqref{ratios}.
\end{proof}

\subsection{The first two sums}
For the profile \eqref{profile} set
\begin{equation}\label{weights}
 \nu(n)=\left(\sum_{\rho} c_{\rho}\prod_{i=1}^K\lambda_{U_{\rho i}}(n+h_i)\right)^2 .
\end{equation}
For a subset $S$ of coordinates let $\nu_S$ denote the square with the factors at $i\in S$ replaced by $U_{\rho i}(0)$. If all $n+h_i$ for $i\in S$ are prime, this leaves the weight unchanged since the divisors in each term are at most $N^\delta$. For fixed $K$ and profile the weights are $N^{o(1)}$ by the divisor bound.

\begin{lemma}\label{masses}
On the sequence in Lemma~\ref{primeBV}, with savings chosen sufficiently large in terms of $K$, one has uniformly in the allowed class $b$
\begin{equation}\label{massesEq}
 \sum_n'\nu(n)=(I+o(1))\MM,\qquad
 \sum_n'\one_{\PP}(n+h_j)\nu(n)=(J+o(1))\MM.
\end{equation}
\end{lemma}
\begin{proof}
Expand the square. In any contributing term the least common multiples $l_i$ are pairwise coprime and coprime to $W$. Write $q=\prod l_i\le N^{2\delta}$. The Chinese remainder theorem counts $N/(Wq)+O(1)$ integers. At each prime of $q$ there are at most $3K$ choices for the coordinate and divisor copies. The fixed coefficient and function bounds therefore give a total rounding error $O(N^{2\delta}(\log N)^{O_K(1)})=o(\MM)$. Lemma~\ref{divlemma} with $\sigma(p)=1/p$ gives the first assertion after summing the profile terms.

For the second sum use $\nu_{\{j\}}$ and expand over the other coordinates. The prime $n+h_j$ lies in a reduced class modulo $Wq$ since no prime of $q$ divides a nonzero difference. We have $Wq<D'$ for large $N$. Lemma~\ref{primeBV} and Remark~\ref{weightsError} replace the prime count by
\begin{equation}\label{primeX}
 \frac{\pi(2N+h_j)-\pi(N+h_j)}{\vp(W)\vp(q)}
\end{equation}
with total error $o(\MM)$. Apply Lemma~\ref{divlemma} with $\sigma(p)=1/(p-1)$ and use $\int_0^\infty U_{\rho j}'=-U_{\rho j}(0)$. The remaining integral is $J$, and $(N/\log N)B^{1-K}/\vp(W)=\MM$. The prime number theorem completes the proof.
\end{proof}

\section{The pair estimate and repeated factors}\label{sec:repair}
Fix $j\ne\ell$, and write $m=n+h_\ell$, $\nu_*=\nu_{\{j,\ell\}}$ and $v(n)=\one_{\PP}(n+h_j)\nu_*(n)$. Put
\begin{equation}\label{sieveparams}
 \alpha=\frac17,\qquad \beta=\frac3{14},\qquad
 Y=N^\alpha,\qquad Z=N^\beta,\qquad D=N^{1/2-4\delta}.
\end{equation}
For positive integers $m$ define
\begin{equation}\label{kt}
 k(m)=\sum_{\substack{Y<p\le Z\\p\mid m}}1,\qquad
 T(m)=\sum_{\substack{m=pqrs\\Y<p<q<r\le Z\\\smin(s)>q}}1 ,
\end{equation}
where $p,q,r$ in a factorization are primes. The letter $r$ in this section and the next denotes a prime within a factorization, independently of the depth parameter. The quantity $k(m)$ counts distinct primes.

\subsection{A sharp square-divisor correction}
The right side of \cite[Lemma 13, (3.5)]{Mer} is $\one_{(m,P(Y))=1}(1-k(m)/2)+T(m)/2$ in our notation. Since $P(q)$ includes $q$ by \cite[Section 1.4]{Mer}, the residual factor $s$ must have $\smin(s)>q$. Wu \cite[Lemma 4.1, pp.~232--233]{Wu} separates a related square term. His (4.4) allows $p_1=p_2$, and he absorbs the $dp_1^2p_3$ contribution into the error in (4.5).

Take $h_\ell=0$ and $N=75000$. Then $N<m\le 2N$ for
\begin{equation}\label{counter}
 m=5^2\cdot7\cdot11\cdot41=78925,\qquad Y<5<7<11\le Z<41 .
\end{equation}
The cutoffs follow from $5^7>75000$ and $11^{14}<75000^3<41^{14}$. Here $k(m)=3$ and the triple $5,7,11$ leaves $205$, divisible by $5$. Thus $T(m)=0$, and the right side of \cite[(3.5)]{Mer} is $-1/2$ while its left side is zero. This phenomenon occurs at arbitrarily large scales. For fixed $h_\ell$, choose distinct primes $p<q<r$ in $[2N^{1/7},3N^{1/7}]$ and a prime $s$ in
\begin{equation}\label{counterfamily}
 \left(\frac{N+h_\ell}{p^2qr},\frac{2N+h_\ell}{p^2qr}\right].
\end{equation}
The prime number theorem supplies such choices for large $N$. Then $s\asymp N^{3/7}>Z$, and $p^2qrs$ gives the same failure. We correct this pointwise step and then estimate the resulting error after summation.

Write $D_2(m)=\sum_{Y<p\le Z}\one_{p^2\mid m}$, counting each prime base once, regardless of its multiplicity. In the repeated case $D_2(m)>0$, the coarse bound $k(m)\le\log(3N)/\log Y\le 2/\alpha$ for $m\le3N$ would allow the correction $(2/\alpha)D_2(m)=14D_2(m)$. Keeping track of the first two prime divisors gives the optimal coefficient.

\begin{lemma}[Optimal square-divisor coefficient]\label{repair}
For the parameters in \eqref{sieveparams}, all sufficiently large $N$ and all integers $N<m\le 3N$, we have
\begin{equation}\label{fixed}
 \one_{(m,P(Z))=1}
 \le \one_{(m,P(Y))=1}\left(1-\frac{k(m)}2\right)
     +\frac{T(m)}2+2D_2(m).
\end{equation}
The constant $2$ is the least real $C$ for which \eqref{fixed} with $CD_2(m)$ in place of $2D_2(m)$ holds throughout this range for all sufficiently large $N$. This remains true on $(N+h_\ell,2N+h_\ell]$ for any fixed nonnegative shift $h_\ell$. After multiplication by $v(n)$ and summation over the progression, the correction contributes $o(\MM)$.
\end{lemma}

\begin{proof}
Let $A(m)$ be the left side of \eqref{fixed}, and let $R(m)$ be the sum of the first two terms on the right. If $\smin(m)\le Y$, every candidate triple leaves a prime at most $Y$ in the residual factor. Thus $T(m)=0$ and $A(m)=R(m)=0$.

Suppose $\smin(m)>Y$. Write $k=k(m)$ and list the distinct prime divisors of $m$ in $(Y,Z]$ as $p_1<\cdots<p_k$. When $k=0,1,2$ the triple sum vanishes and $R(m)-A(m)$ is respectively $0,1/2,0$. When $k\ge3$, any contributing factorization must have $p=p_1$ and $q=p_2$. Indeed, a prime divisor at most $q$ omitted from the pair $p,q$ cannot be $r$ and would have to divide $s$. If $p_1^2\mid m$ or $p_2^2\mid m$, a copy of the corresponding prime still divides $s$, so $T(m)=0$. Otherwise each of $p_3,\ldots,p_k$ gives exactly one choice of $r$, since the remaining factor then has no prime divisor at most $p_2$. Repetitions of these later primes are immaterial. Hence for $\smin(m)>Y$ and $k\ge3$ the exact defect is
\begin{equation}\label{defect}
 A(m)-R(m)=\frac{k-2}{2}\,
 \one_{\{p_1^2\mid m\ \mathrm{or}\ p_2^2\mid m\}} .
\end{equation}

If $D_2(m)>0$, at least $k+1$ prime factors counted with multiplicity exceed $Y$, so
\begin{equation}\label{repeatcount}
 N^{(k+1)/7}=Y^{k+1}<m\le3N .
\end{equation}
For $N>3^7$ this forces $k\le6$. The defect in \eqref{defect} is therefore at most $(6-2)/2=2\le 2D_2(m)$. When $D_2(m)=0$ there is no positive defect. This proves \eqref{fixed}.

For sharpness, the prime number theorem supplies six distinct primes
\begin{equation}\label{six}
 \frac{101}{100}Y<p_1<p_2<\cdots<p_6\le\frac{21}{20}Y
\end{equation}
for every sufficiently large $N$. Indeed the number of primes in this interval is asymptotic to $Y/(25\log Y)$, and its upper endpoint is below $Z$ since $Z/Y=N^{1/14}$. Put $m=p_1^2p_2p_3p_4p_5p_6$. Then
\begin{equation}\label{sharpinterval}
 N+h_\ell<\left(\frac{101}{100}\right)^7N<m
 \le\left(\frac{21}{20}\right)^7N<2N
\end{equation}
for every fixed $h_\ell\ge0$ and all sufficiently large $N$, using $21^7<2\cdot20^7$. Here $D_2(m)=1$, $k=6$, $T(m)=0$ and $A(m)=0$. Thus $R(m)=-2$. Any proposed coefficient $C$ must satisfy $0\le-2+C$. This proves optimality in both intervals.

Finally, for $Y<p\le Z$ one has $(p,W)=1$. The conditions $n\equiv b\bmod W$ and $p^2\mid n+h_\ell$ select one residue class modulo $Wp^2$. Since $v(n)\le N^{o(1)}$ by the divisor bound, we obtain
\begin{align}
 \frac{1}{\MM}\sum_n' v(n)\,2D_2(n+h_\ell)
 &\ll \frac{N^{o(1)}}{\MM}\sum_{Y<p\le Z}
       \left(\frac{N}{Wp^2}+1\right)\notag\\
 &\ll N^{o(1)}B^K\left(N^{-1/7}+W N^{-11/14}\right)=o(1)
 \label{sqerror}
\end{align}
by \eqref{Wsize} and \eqref{massnotation}, with $K$ fixed.
\end{proof}

Set
\begin{equation}\label{S123}
 S_1=\sum_n' v(n)\one_{(m,P(Y))=1},\qquad
 S_2=\sum_n' v(n)\one_{(m,P(Y))=1}k(m),\qquad
 S_3=\sum_n' v(n)T(m).
\end{equation}
Since the weight for two primes is unchanged by the replacements defining $\nu_*$, Lemma~\ref{repair} gives
\begin{equation}\label{pairsplit}
 \sum_n'\one_{\PP}(n+h_j)\one_{\PP}(n+h_\ell)\nu(n)
 \le S_1-\tfrac12 S_2+\tfrac12 S_3+o(\MM).
\end{equation}

\begin{remark}[Scope of the correction]\label{rem:scope}
The examples disprove the pointwise assertion in \cite[(3.5)]{Mer}. They do not decide whether the exact averaged inequality of \cite[Lemma 13]{Mer} holds without an error term. The allowance in \eqref{pairsplit} suffices here. The sharpness assertion concerns only the coefficient of $D_2$ in the pointwise inequality.

The same error estimate applies in the setting of \cite[Proposition 12 and Section 6]{Mer}. In that notation let $Z_*=Z_{N^{4\eps}}$ be the possible exceptional prime, or $1$ if absent. By \cite[Lemma 7 and (2.1)]{Mer}, $Z_*\le (N^{4\eps})^{1/\log_2(N^{4\eps})}=N^{o(1)}$. On the support of $\nu_{\HH,j,\ell}(n)$ in the proof of \cite[Proposition 12]{Mer} one has $(m,Z_*)=1$. Thus replacing $P(y)$ by $P_0(y)=\prod_{p\le y,\,p\nmid Z_*}p$ leaves the coprimality tests unchanged for $m$ and every residual divisor of $m$. The shifts in that proposition lie in $[0,N]$, so $N<m\le3N$. For fixed $K$ and fixed profiles the divisor bound therefore gives $\nu_{\HH,j,\ell}(n)\le N^{o(1)}$ uniformly in the permitted shifts. In the notation of \cite{Mer} we have $W\le N^{\eps+o(1)}$ and $B\le\log N$.

For fixed $0<\alpha<\beta<1/4$ take $Y=N^\alpha$ and $Z=N^\beta$. The proof of \eqref{defect} is unchanged and $k\le\log(3N)/(\alpha\log N)$, so $(2/\alpha)D_2(m)$ suffices. For each $Y<p\le Z$ we have $p\nmid W$ for large $N$. Hence $n\equiv b\bmod W$ and $p^2\mid n+h_\ell$ select one class modulo $Wp^2$. This class contains at most $N/(Wp^2)+1$ integers in $(N,2N]$ for every $b$ and $h_\ell$. As in \eqref{sqerror}, the total weighted correction $E_{\rm sq}$ satisfies
\begin{equation}\label{mererror}
 \frac{E_{\rm sq}}{NB^{-K}/W}\ll_\alpha N^{o(1)} B^K\left(N^{-\alpha}+WN^{\beta-1}\right)=o(1)
\end{equation}
for $\eps<1-\beta$, uniformly in the shifts and the class $b$ of \cite[Proposition 12]{Mer}. The sharp coefficient $2$ in Lemma~\ref{repair} uses the specific exponents chosen in \cite[p.~21]{Mer}.

For a fixed symmetric profile with $L_K(F)>0$, \eqref{mererror} gives $E_{\rm sq}=o(NB^{-K}L_K(F)/W)$. Thus, using the estimates for $S_1,S_2,S_3$ in \cite[Sections 3 and 6]{Mer}, the correction adds only $o(1)$ to the coefficient $3.99+O(\delta)$ in Proposition~12. For fixed $\delta>0$ this is absorbed in $O(\delta)$.

Now suppose the fixed symmetric profile satisfies $L_K(F)=0$. In the notation of \cite[(3.1)--(3.3)]{Mer}, put $\Phi(\mathbf t)=\sum_{\rho=1}^J\prod_{i=1}^K F_{i,\rho}(t_i)$, so that $F=\partial_1\cdots\partial_K\Phi$. Since $L_K(F)$ is the integral of the square of the two-coordinate marginal, continuity and symmetry imply that integrating $F$ over $[0,\infty)^2$ in any two coordinates $j,\ell$ gives the zero function of the remaining coordinates. Integrating in each remaining coordinate from $t_i$ to infinity and using compact support gives $\Phi(\mathbf t)=0$ whenever $t_j=t_\ell=0$. Hence all coefficients with $d_j=d_\ell=1$ vanish. When both shifts give primes, the support condition $\prod_i d_i\le N^\delta<N$ forces $d_j=d_\ell=1$, so the pair sum vanishes.

Thus the square-divisor correction causes no loss in Merikoski's deduction of Proposition~19 from the pair bound, or of Proposition~18 from Proposition~19 \cite[Section 4]{Mer}. Proposition~18 is the partition result for four equal parts used by Li and Ma \cite{LM} and Osman \cite{Osman}.
\end{remark}

\subsection{Separating small prime divisors}
The overlap of a divisor in the weight with a sieving divisor cannot in general be dropped at the smallest primes. Merikoski addresses this in \cite[Section 6]{Mer}. We use a direct truncation for those primes, retaining the derivative integrals in Lemma~\ref{divlemma}.

\begin{lemma}\label{almost}
Set $z=\exp((\log N)^{1/3})$. For squarefree $d\le D$ with $\smin(d)>z$ put
\begin{equation}\label{Ad}
 A_d=\sideset{}{'}\sum_{\substack{n\\d\mid m\\(m,P(z))=1}}
 v(n),\qquad m=n+h_\ell .
\end{equation}
For any prescribed fixed $H_1>0$, with the savings in Section~\ref{sec:dist} sufficiently large, there is a common $\mathcal X$ such that
\begin{align}
 A_d&=\frac{\mathcal X}{\vp(d)}+r_d,\qquad
 \sum_{\substack{d\le D\\\smin(d)>z}}^\flat |r_d|
 \ll_{H_1,K,F}\frac{N}{W(\log N)^{H_1}},\label{remainder}\\
 \mathcal X&=(L+o(1))\frac{N B^{2-K}}{\vp(W)\log N}
                  \prod_{w<p\le z}(1-1/p).\label{Xmain}
\end{align}
\end{lemma}
\begin{proof}
The primes up to $w$ already miss $m$. For $w<p\le z$ bracket the coprimality indicator by its two consecutive inclusion--exclusion truncations at $J_0=\lfloor(\log_2 N)^2\rfloor$ and $J_0+1$. One is an upper bound and the other a lower bound before expanding the square, since $v(n)\ge0$. The new squarefree divisor $e$ of $m$ has size at most $z^{J_0+1}=N^{o(1)}$.

Expand $\nu_*$ in each truncation. Use $Q=\prod_{i\ne j,\ell}[d_i,e_i]\le N^{2\delta}$ for the product of the coordinate least common multiples. The nonzero terms have pairwise coprime least common multiples, prime to $Wde$. These restrictions are exact by the condition on the fixed differences. Denote their signed expansion coefficients, before imposing $(Q,de)=1$, by $a_{\mathbf d,\mathbf e}$, including both replaced coordinates and the sum over profile terms. The prime $n+h_j$ is in a reduced class modulo
\begin{equation}\label{modq}
 WQde\le W N^{2\delta} D N^{o(1)}<D'.
\end{equation}
At a given modulus, each prime outside $W$ is assigned to $d$, to $e$, or to one coordinate and one or both copies there. Thus a fixed divisor function bounds the multiplicities even when summing the absolute errors over $d$. By Lemma~\ref{primeBV} and Remark~\ref{weightsError}, each truncation may be evaluated using \eqref{primeX} with $q=Qde$, within the error budget of \eqref{remainder}.

Write $\Pi_j=\pi(2N+h_j)-\pi(N+h_j)$. Completing the sum over $e$ gives the main expression
\begin{equation}\label{mainexactd}
 \frac{\Pi_j}{\vp(W)\vp(d)}
 \sum_{\substack{\mathbf d,\mathbf e\\(Q,d)=1}}^{\prime\prime}
 \frac{a_{\mathbf d,\mathbf e}}{\vp(Q)}
 \prod_{\substack{w<p\le z\\p\nmid Q}}\left(1-\frac1{p-1}\right).
\end{equation}
The double prime retains the pairwise restrictions on the coordinates and $W$. The absolute tail of each truncated product is at most
\begin{equation}\label{tail}
 \sum_{i>J_0}\frac{(C\log_2 N)^i}{i!}\ll_H(\log N)^{-H}
\end{equation}
for every fixed $H$ by the factorial bound. All other absolute reciprocal sums over $d$ and the coordinates cost at most fixed powers of $\log N$, by the same prime assignments. This proves the required precision for completing both bounds.

We now remove $(Q,d)=1$ only in \eqref{mainexactd}. A shared prime $p>z$ entails two reciprocal factors $1/(p-1)$, with at most $3K$ possible assignments in $Q$. Bounding all other factors absolutely and summing over $d$ gives a total error
\begin{equation}\label{overlap}
 \ll_{K,F} \frac{N}{W}(\log N)^{O_K(1)}\sum_{p>z}\frac1{(p-1)^2}
 \ll_{K,F} \frac{N}{Wz}(\log N)^{O_K(1)}.
\end{equation}
Define $\mathcal X$ by the resulting unrestricted expression times $\vp(d)$. It is independent of $d$. Bracketing by the two evaluated sums now gives \eqref{remainder}.

Extracting the full product over $w<p\le z$ changes the local weight for $p\mid Q$ in this range from $1/(p-1)$ to $1/(p-2)$. Both weights satisfy Lemma~\ref{divlemma}. Also
\begin{equation}\label{localadjust}
 \prod_{w<p\le z}\left(1-\frac1{p-1}\right)
 =(1+o(1))\prod_{w<p\le z}(1-1/p),
\end{equation}
since the ratios are $1+O(p^{-2})$. The two replaced coordinates integrate out of $F$, giving $L$. Lemma~\ref{divlemma} and the prime number theorem yield \eqref{Xmain}.
\end{proof}

\subsection{The linear sieve}
Let $\gamma_E$ be Euler's constant. For clarity the dimension-one sieve functions $F_{\mathrm{lin}},f_{\mathrm{lin}}$ are normalized by
\begin{align}
 sF_{\mathrm{lin}}(s)&=2\e^{\gamma_E}\quad(1\le s\le3),&
 f_{\mathrm{lin}}(s)&=0\quad(0<s\le2),\label{linearbase}\\
 (sF_{\mathrm{lin}}(s))'&=f_{\mathrm{lin}}(s-1)\quad(s>3),&
 (sf_{\mathrm{lin}}(s))'&=F_{\mathrm{lin}}(s-1)\quad(s>2).\label{linearfun}
\end{align}
In particular $sf_{\mathrm{lin}}(s)=2\e^{\gamma_E}\log(s-1)$ for $2\le s\le4$.

\begin{lemma}\label{linear}
For the profile of Lemma~\ref{profilelemma} and $0<\delta<1/100$, we have
\begin{align}
 \frac{S_1-S_2/2}{\MM L}
 &\le \Omega_1(\delta)-\Omega_2(\delta)+o(1),\label{firsttwo}\\
 \Omega_1(d)&=\frac{F_{\mathrm{lin}}((1/2-4d)/\alpha)}{\alpha\e^{\gamma_E}},\notag\\
 \Omega_2(d)&=\frac1{2\alpha\e^{\gamma_E}}\int_\alpha^\beta
 f_{\mathrm{lin}}\left(\frac{1/2-4d-t}{\alpha}\right)\frac{\dd t}t
 \qquad(0\le d<1/100).\label{omega12}
\end{align}
Write $\Omega_i=\Omega_i(0)$ for $i=1,2$.
\end{lemma}
\begin{proof}
Apply the dimension-one linear sieve \cite[Chapters 11--12]{FI}, in the form \cite[Lemma 14]{Mer}, to the nonnegative sequence on $m$ in Lemma~\ref{almost}. Use sieving primes $z<p\le Y$ and density $g(p)=1/(p-1)$ there. More explicitly, place the weight of $m$ at the integer $\gcd(m,P(Y)/P(z))$ and put $g(p)=0$ outside this prime range. Divisibility by a squarefree product of sieving primes is unchanged, while the remainders at moduli with an outside prime vanish. Apply the same construction below after first imposing $p\mid m$ for a fixed $p>Y$. On any subinterval the inverse product satisfies the dimension-one bound
\begin{equation}\label{dimension}
 \prod_{u<p\le v}(1-g(p))^{-1}
 \le\frac{\log v}{\log u}\left(1+O(1/\log u)\right)
 \quad (z\le u<v\le Y)
\end{equation}
by Mertens' theorem and the convergent correction factors. For $2\le u<z$ the same bound follows from $g(p)=0$ for $p\le z$ and $\log u\le\log z$, with the product equal to one when $v\le z$. Changing to the interval $u\le p<v$ used in \cite[Lemma 14]{Mer} costs at most a factor $1+O(1/u)$, absorbed by \eqref{dimension}. Put $V=\prod_{z<p\le Y}(1-g(p))$. The upper sieve at level $D$ gives
\begin{equation}\label{upperlin}
 S_1\le\mathcal X V\left(F_{\mathrm{lin}}\left(\frac{\log D}{\log Y}\right)+o(1)\right)+o(\MM).
\end{equation}
For each $Y<p\le Z$ first require $p\mid m$ and use the lower sieve at level $D/p$. Its main mass is $\mathcal X/(p-1)$ and the remainders are $r_{pd}$ with $d$ supported on $(z,Y]$. Each modulus occurs at most once across these sums because $p$ is the unique prime above $Y$. Thus
\begin{equation}\label{lowerlin}
 S_2\ge\mathcal X V\sum_{Y<p\le Z}\frac{1}{p-1}
 \left(f_{\mathrm{lin}}\left(\frac{\log(D/p)}{\log Y}\right)+o(1)\right)-o(\MM).
\end{equation}
The upper sieve parameter equals $7/2-28\delta$. The lower parameters are in $[2-28\delta,5/2-28\delta]$, a compact subinterval of $(1,\infty)$. Both levels are at least a fixed positive power of $N$, and the reciprocal prime sum is bounded. We chose $H_1>K+2$ in \eqref{remainder}.

By \eqref{Xmain}, \eqref{localadjust} and Mertens' product theorem,
\begin{equation}\label{productmass}
 \frac{\mathcal X V}{\MM L}
 =(1+o(1))B\prod_{w<p\le Y}(1-1/p)
 =\frac{\e^{-\gamma_E}}\alpha+o(1).
\end{equation}
Replacing $1/(p-1)$ by $1/p$ costs $O(1/Y)$ in the prime sum. Prime partial summation with $t=\log p/\log N$ then gives the integral against $\dd t/t$, since $f_{\mathrm{lin}}$ is continuous and piecewise smooth on the parameter range. Combining \eqref{upperlin}--\eqref{productmass} proves the lemma.
\end{proof}

\section{Switching and the partition estimate}\label{sec:close}
\subsection{Distribution of the factorizations}
Write $h_T(m)=T(m)\one_{N+h_\ell<m\le2N+h_\ell}$. For $m\asymp N$ the number of prime divisors exceeding $Y$ is bounded, so $T(m)\ll1$.

\begin{lemma}\label{switchdist}
For each prescribed $H_2>0$, along the sequence of Section~\ref{sec:dist} with $\gamma$ sufficiently small,
\begin{equation}\label{Tdist}
 \sum_{\substack{k\le D'\\W\mid k}}^\flat\mathcal D(h_T;k)
 \ll \frac{N}{W(\log N)^{H_2}}.
\end{equation}
\end{lemma}
\begin{proof}
Put $\theta=(\log N)^{-A_0}$ with $A_0>H_2+10$. Choose the saving exponent in Lemma~\ref{conv} greater than $H_2+2A_0+4$, before fixing $\gamma$. Partition $(Y,Z]$ into disjoint intervals of ratio at most $1+\theta$, with all but possibly the last of this ratio. For $p,q$ in distinct intervals we can enforce $p<q$ by their interval order. For the $p$-interval $I=(P,P']$ replace the restriction on $qrs$ by
\begin{equation}\label{box}
 (N+h_\ell)/P<qrs\le(2N+h_\ell)/P.
\end{equation}
In a pair of ordered intervals the resulting sequence is $f_I*g$, where $g(u)$ counts factorizations $u=qrs$ with $q$ in the second interval, $q<r\le Z$, $\smin(s)>q$, and \eqref{box}. It is bounded because $u\ll N$ has a bounded number of prime divisors exceeding $Y$, and its support has $u\asymp N/P$, $\smin(u)>Y$. Lemma~\ref{conv} applies. The number of ordered interval pairs is $O((\log N)^{2A_0+2})$ and can be absorbed in the prescribed initial saving.

We bound both the omitted same-interval pairs and the error in \eqref{box}. In a reduced class modulo $k$, pairs with $(pq,k)>1$ make no contribution. For each remaining $p,q$, the integer $rs$ lies in one class modulo $k$, and the number of choices for $r$ at a fixed product is bounded. For same-interval pairs the count is thus $O(N/(kpq)+1)$, and for the endpoint errors it is $O(\theta N/(kpq)+1)$ because the changed product belongs to intervals of total length $O(\theta N)$ at the two endpoints. The same-interval main lengths gain a factor $\theta+O(1/Y)$ from
\begin{equation}\label{shortharm}
 \sum_{q/(1+\theta)<p\le q}\frac1p\ll\theta+1/Y .
\end{equation}
The remaining prime reciprocal sums in $(Y,Z]$ are $O(1)$. Thus the total count of errors per reduced class is $O((\theta+1/Y)N/k+Z^2)$. Setting $k=1$ also bounds the unrestricted error. After division of the latter by $\vp(k)$ and summation, \eqref{phisum} bounds the overall cost by
\begin{equation}\label{boxerror}
 \ll (\theta+1/Y)\frac{N\log N}{\vp(W)}
      +\frac{Z^2 D'}W+\frac{Z^2\log N}{\vp(W)}.
\end{equation}
Since $2\beta+1/2=13/14<1$, this is sufficient. This argument also covers the clipped last interval.
\end{proof}

\subsection{The switched upper bound}
Let $\omega$ be Buchstab's function, defined by $u\omega(u)=1$ for $1\le u\le2$ and $(u\omega(u))'=\omega(u-1)$ for $u>2$. Write
\begin{equation}\label{I3}
 I_3=\int_{\alpha<u_1<u_2<u_3<\beta}
 \omega\left(\frac{1-u_1-u_2-u_3}{u_2}\right)
 \frac{\dd u_1\dd u_2\dd u_3}{u_1 u_2^2 u_3}.
\end{equation}

We give the uniform rough-number estimate needed below. For $\Phi(x,q)=\#\{s\in\N:s\le x,\ \smin(s)>q\}$ and $u=\log x/\log q$, one has
\begin{equation}\label{buchstabuniform}
 \Phi(x,q)=\frac{x}{\log q}\big(\omega(u)+o(1)\big)
\end{equation}
as $q\to\infty$, uniformly on each compact subinterval of $1<u<\infty$. See also \cite[Lemma 12.1]{FI} and \cite[(3.8)]{Mer} for the rough-number estimate. We include the argument to make the uniformity across $u=2$ explicit.

For $1\le u\le2$ the identity $\Phi(x,q)=1+\pi(x)-\pi(q)$ gives $\Phi(x,q)\ll x/\log q$ and proves \eqref{buchstabuniform} away from $u=1$ by the prime number theorem. Suppose the formula holds on $[1+\xi,j]$ for every fixed $0<\xi<1$, with $j\ge2$ an integer. For $2\le u\le j+1$, classify composites by their least prime divisor $p$. Those divisible by $p^2$ contribute at most $x\sum_{p>q}p^{-2}\ll x/q$. Consequently
\begin{equation}\label{buchstabclass}
 \Phi(x,q)=1+\pi(x)-\pi(q)
 +\sum_{q<p\le\sqrt x}\big(\Phi(x/p,p)-1\big)+O(x/q).
\end{equation}
Set $v=\log x/\log p$. The part with $2\le v<2+\xi$ is bounded by a constant times $x\sum_{x^{1/(2+\xi)}<p\le\sqrt x}1/(p\log p)$, which is $O((\xi+o(1))x/\log x)$ by prime partial summation. On $2+\xi\le v\le u$ apply the induction hypothesis at $v-1$. This range is empty if $u<2+\xi$. The total cost of the subtracted ones is $O(\sqrt x)$. Using $\dd t/(t\log^2t)=-\dd v/\log x$ for $v=\log x/\log t$ in prime partial summation gives
\begin{equation}\label{buchstabpass}
 \frac{\log x}{x}\Phi(x,q)
 =1+\int_2^u\omega(v-1)\dd v+O_j(\xi)+o_{j,\xi}(1).
\end{equation}
Here the missing integration range has length at most $\xi$. The partial summation errors are uniform since $p\ge q\to\infty$ and $\omega$ has bounded variation on $[1,j]$. Letting $q\to\infty$ first and then $\xi\downarrow0$ completes the induction, since $1+\int_2^u\omega(v-1)\dd v=u\omega(u)$.

\begin{lemma}\label{S3lemma}
With $S_3$ as in \eqref{S123},
\begin{equation}\label{third}
 S_3\le \left(\frac{4I_3}{1-16\delta}+o(1)\right)\MM L .
\end{equation}
\end{lemma}
\begin{proof}
First we compute the total number of factorizations. For $p<q<r$ in $(Y,Z]$ put $x=N/(pqr)$ and $u_i$ equal to the logarithms of $p,q,r$, respectively, divided by $\log N$. Then
\begin{equation}\label{argument}
 \frac53\le\frac{\log x}{\log q}
 =\frac{1-u_1-u_2-u_3}{u_2}\le4 .
\end{equation}
Apply \eqref{buchstabuniform} at $2x$ and $x$ and subtract. The arguments of $\omega$ differ by $\log 2/\log q$, so uniform continuity on $[5/3,5]$ gives
\begin{equation}\label{rough}
 \#\{x<s\le2x:\smin(s)>q\}
 =\frac{x}{\log q}\big(\omega(\log x/\log q)+o(1)\big)
\end{equation}
uniformly on this compact range. The fixed endpoint shifts $h_\ell/(pqr)$ cost $O(1)$ per triple and $O(Z^3)=o(N/\log N)$ in total. In the resulting sum each prime is weighted by its reciprocal. The prime number theorem gives weak convergence of $\sum_{Y<p\le Z}p^{-1}\delta_{\log p/\log N}$ to $\dd u/u$ on $[\alpha,\beta]$, where $\delta_x$ denotes a point mass. The ordering boundaries have measure zero and the integrand is bounded and continuous away from them. Thus
\begin{equation}\label{Tmass}
 \sum_m h_T(m)=(I_3+o(1))\frac N{\log N}.
\end{equation}

Following the switch in \cite[Lemma 17]{Mer}, replace the primality condition at $n+h_j$ by a square. Take a smooth $G$ with $G(0)=1$, supported in $[0,\sigma]$ for $\sigma=1/4-2\delta$, and with
\begin{equation}\label{ramp}
 \int_0^\infty G'(t)^2\dd t\le \frac{4}{1-16\delta}.
\end{equation}
For example integrate a smooth function between zero and one, supported inside $[0,\sigma]$ and equal to one on $[\delta,\sigma-\delta]$, from $t$ to $\infty$, and divide by its total integral. The squared derivative integral is at most $1/(\sigma-2\delta)=4/(1-16\delta)$, since the integral of the square of the cutoff is bounded by its integral. For $n+h_j$ prime, $\lambda_G(n+h_j)=1$. Hence
\begin{equation}\label{squaredswitch}
 S_3\le\sum_n' h_T(n+h_\ell)\nu_*(n)\lambda_G(n+h_j)^2 .
\end{equation}
The new pair of divisors belongs to coordinate $j$, while coordinate $\ell$ has no divisor. The modulus in the expansion is at most
\begin{equation}\label{switchlevel}
 WN^{2\delta+2\sigma}=WN^{1/2-2\delta}<D' .
\end{equation}
It is squarefree and the class for $n+h_\ell$ is reduced by the fixed differences. Lemma~\ref{switchdist} with Remark~\ref{weightsError} replaces each count by its total divided by the totient of the modulus, with total error $o(\MM)$. Lemma~\ref{divlemma} for the $K-1$ active coordinates yields
\begin{equation}\label{switchmass}
 S_3\le
 \frac{\sum_m h_T(m)}{\vp(W)}B^{1-K}
 \left(L\int_0^\infty G'(t)^2\dd t+o(1)\right)+o(\MM).
\end{equation}
The $K-2$ original coordinates contribute $L$ and the new coordinate contributes the integral in \eqref{ramp}. Using \eqref{Tmass} and \eqref{massnotation} proves \eqref{third}.
\end{proof}

\subsection{An analytic inequality below four}
\begin{lemma}\label{analytic}
With $\Omega_i=\Omega_i(0)$ from \eqref{omega12} and $I_3$ from \eqref{I3},
\begin{equation}\label{gapconstant}
 \Omega_1-\Omega_2+2I_3<\frac{3987}{1000}.
\end{equation}
\end{lemma}
\begin{proof}
Integrate $(sF_{\mathrm{lin}}(s))'$ from $3$ to $7/2$ and use $f_{\mathrm{lin}}(s)=2\e^{\gamma_E}\log(s-1)/s$ on $[2,4]$. The substitutions $x=s-3$ in this integral and $x=3/2-7t$ in $\Omega_2$ give
\begin{align}
 \Omega_1&=4+4\int_0^{1/2}\frac{\log(1+x)}{2+x}\dd x,\notag\\
 \Omega_2&=7\int_0^{1/2}\frac{\log(1+x)}{(2+x)(3/2-x)}\dd x .\label{trans}
\end{align}
Taking the difference first gives a single positive saving
\begin{equation}\label{saving}
 4-\Omega_1+\Omega_2
 =\int_0^{1/2}\frac{(1+4x)\log(1+x)}{3-x/2-x^2}\dd x .
\end{equation}
On this interval $\log(1+x)\ge x-x^2/2+x^3/3-x^4/4\ge0$, and the reciprocal of the denominator is at least $(1+(x+2x^2)/6)/3$ by the geometric series. Integration of the polynomial gives
\begin{align}
 4-\Omega_1+\Omega_2
 &\ge\frac13\int_0^{1/2}(1+4x)\left(1+\frac{x+2x^2}{6}\right)
       \left(x-\frac{x^2}{2}+\frac{x^3}{3}-\frac{x^4}{4}\right)\dd x
 =\frac{25331}{276480} .\label{rational}
\end{align}

We next bound $\omega(u)\le3/5$ for $u\ge5/3$. Up to $2$ this follows from $\omega(u)=1/u$. On $[2,3]$ use $u\omega(u)=1+\log(u-1)$. The minimum of $3u/5-1-\log(u-1)$ is $3/5-\log(5/3)>0$, since $\exp(3/5)>1+3/5+(3/5)^2/2>5/3$. Beyond $3$ integrate the differential equation on successive unit intervals. The bound thus applies throughout \eqref{argument}.

Put $h=\log(\beta/\alpha)=\log(3/2)$. Integrating first over $u_1,u_3$ and then writing $u_2=\alpha\e^y$ gives
\begin{align}
 2I_3&\le\frac65\int_\alpha^\beta
       \log(u/\alpha)\log(\beta/u)\frac{\dd u}{u^2}
       =\frac{42}5\int_0^h y(h-y)\e^{-y}\dd y \notag\\
 &\le\frac{42}5\int_0^h y(h-y)\left(1-\frac{y}{3h}\right)\dd y
       =\frac76 h^3 .\label{chord}
\end{align}
The last inequality uses the chord of the convex exponential between $0$ and $h$. Since $\sum_{j=0}^4 (203/500)^j/j!>3/2$, we have $h<203/500$. Combining \eqref{rational} and \eqref{chord} gives
\begin{equation}\label{finalconstant}
 \Omega_1-\Omega_2+2I_3
 <4-\frac{25331}{276480}+\frac76\left(\frac{203}{500}\right)^3
 <\frac{3987}{1000} . \qedhere
\end{equation}
\end{proof}

\subsection{Completion of the partition argument}
We record explicitly the loss from lowering the sieve levels. Put $F_0=\e^{-\gamma_E}F_{\mathrm{lin}}$ and $f_0=\e^{-\gamma_E}f_{\mathrm{lin}}$. For $3\le s\le 7/2$ we have
\begin{equation}\label{F0compact}
 F_0(s)=\frac2s\left(1+\int_0^{s-3}\frac{\log(1+x)}{2+x}\dd x\right)
 \le\frac23\left(1+\frac1{16}\right)=\frac{17}{24},
\end{equation}
since the integrand is at most $x/2$. Also $0\le f_0(s-1)\le1/2$ on this interval. It follows from \eqref{linearfun} that $|F_0'(s)|=|f_0(s-1)-F_0(s)|/s\le17/72<1/4$. On $[1,5/2]$ the function $f_0$ is $1$-Lipschitz. Indeed it vanishes up to $2$ and on $(2,5/2]$ its derivative is
$2/(s(s-1))-2\log(s-1)/s^2$, which lies between zero and one by $\log(s-1)\le s-2$.

For $0<\delta<1/100$ the shift of each argument in \eqref{omega12} is $28\delta$. The preceding bounds give
\begin{align}
 |\Omega_1(\delta)-\Omega_1|&\le49\delta,\notag\\
 |\Omega_2(\delta)-\Omega_2|&\le98\log(3/2)\delta<49\delta.\label{levelcost}
\end{align}
By \eqref{chord} and $\log(3/2)<203/500$, $2I_3<2/25$, so the extra contribution from half of \eqref{third} satisfies
\begin{equation}\label{switchcost}
 \frac{2I_3}{1-16\delta}-2I_3=\frac{32I_3\delta}{1-16\delta}<2\delta.
\end{equation}
Combining \eqref{pairsplit}, Lemmas~\ref{linear}, \ref{S3lemma} and \ref{analytic} with \eqref{levelcost}--\eqref{switchcost}, we obtain, for $j\ne\ell$,
\begin{equation}\label{explicitpair}
 \frac{1}{\MM L}\sum_n'\one_{\PP}(n+h_j)\one_{\PP}(n+h_\ell)\nu(n)
 \le \frac{3987}{1000}+100\delta+o(1).
\end{equation}
Fix $\delta=10^{-5}$. The bound in \eqref{explicitpair} is then $3.988+o(1)$. The profile is fixed as $N\to\infty$, so $L>0$ is fixed.

\begin{proof}[Proof of Proposition~\ref{partition}]
Let $v_i(n)$ count prime shifts in part $i$. Over nonnegative integers $v$ the maximum of $v-\binom v2/M$ is $(M+1)/2$, attained at $M,M+1$. Thus it suffices to obtain a positive weighted sum of
\begin{equation}\label{signed}
 \sum_{i=1}^M\left(v_i(n)-\frac1M\binom{v_i(n)}2\right)
 -\frac{A(M+1)}2 .
\end{equation}
If at most $A$ parts are occupied the expression is nonpositive.

Choose $\lambda=AM^2/(M-1)$ in Lemma~\ref{profilelemma}. Multiply \eqref{signed} by $\nu(n)$ and sum over the progression. By \eqref{massesEq} and \eqref{explicitpair}, division by $\MM I$ gives a lower bound of
\begin{equation}\label{weightedlower}
 \frac{KJ}{I}-\frac{A(M+1)}2-3.988\binom{K/M}2\frac LI+o(1).
\end{equation}
There are $M\binom{K/M}2$ within-part pairs, each with coefficient $-1/M$. By \eqref{ratios}, the first three terms in \eqref{weightedlower} are at least
\begin{align}
 \lambda-\frac{A(M+1)}2-\frac{M-1}{2A}\frac{\lambda^2}{M^2}+o_K(1)
 =\frac{A}{2(M-1)}+o_K(1),\label{positive}
\end{align}
since $3.988<3.99\le(M-1)/A$. With $A,\delta$ fixed, choose $K$ a multiple of $M$ large enough that the error in \eqref{positive} is less than half the main term. Fix the profile. Choose $H_1$ in Lemma~\ref{almost} and $H_2$ in Lemma~\ref{switchdist} large enough for the weighted errors, then $A_0>H_2+10$. Choose the initial distribution savings to absorb the interval count, the conductor estimates and the divisor weights. Finally choose $\gamma$ sufficiently small as in Lemma~\ref{primeBV}, put $\eps=\gamma/100$, and take $N$ sufficiently large on its sequence. The $o(1)$ in \eqref{weightedlower} is then smaller than the remaining margin, uniformly in $b$. Nonnegativity of the weights gives an $n$ with at least $A+1$ occupied parts, as required.
\end{proof}

\end{document}